\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,array}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{xcolor}
\usepackage[unicode,colorlinks,linkcolor=blue!35!black,citecolor=blue!35!black,urlcolor=blue!35!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ball}{\overline B}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\Pop}{\operatorname{ab}}

\newcommand{\one}{\mathbf 1}

\allowdisplaybreaks[1]
\title[Classical n-bonacci Rauzy tiles]{Closed-Ball and Boundary-Sphere Classification of Classical \(n\)-bonacci Central Rauzy Tiles}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\hypersetup{pdftitle={Closed-Ball and Boundary-Sphere Classification of Classical n-bonacci Central Rauzy Tiles},pdfauthor={Chunqing Liu and Chuyu Liu}}
\begin{document}

\begin{abstract}
For the classical \(n\)-bonacci substitution, the original central Rauzy
tile is homeomorphic to a closed \((n-1)\)-ball exactly for \(n=2,3,4\).
Its ambient boundary is homeomorphic to \(S^{n-2}\) for exactly the same
orders. For each \(n\ge5\) we construct a point approached by two
separated parts of the interior and by the exterior. The essential
combinatorial step is to account for every address of that point.
For \(n\ge10\), a fixed column deletion sends any additional address
to an additional address at the preceding order; seven exact base
cases exclude all such addresses. The resulting cut has depth at most
ten throughout the negative range. Invariance of domain obstructs
the filled ball, while natural Čech--Alexander duality obstructs
the boundary sphere, without assuming a locally flat embedding.
The two classification statements have Lean verification.
\end{abstract}
\maketitle

\section{Introduction and statement}\label{sec:intro}

Let \(n\ge2\). On \(\{0,\ldots,n-1\}\), set
\[
 \sigma_n(i)=0(i+1)\quad(0\le i<n-1),\qquad
 \sigma_n(n-1)=0 .
\]
Let \(u=\lim_{m\to\infty}\sigma_n^m(0)\) be the one-sided fixed word and let
\(\Pop(v)\) record the letter counts of a finite word \(v\). Write \(M=M_n\)
for the incidence matrix in the column convention:
\[
 M(c_0,\ldots,c_{n-1})=\left(\sum_{i=0}^{n-1}c_i,c_0,\ldots,c_{n-2}\right).
\]
If \(\beta>1\) is the Perron root and \(P\) projects along its eigenline onto
the sum-zero hyperplane \(S_n\), define
\begin{equation}\label{eq:K}
 K_n=\overline{\{P\Pop(u_0\cdots u_{m-1}):m\ge0\}}\subset S_n .
\end{equation}
The empty prefix is included. Projection along the same line onto the
contracting hyperplane instead gives the image of \eqref{eq:K} under a
linear isomorphism. This choice of coordinates therefore does not affect
the question.

\begin{theorem}[Closed-ball classification]\label{thm:main}
Let \(\Ball^d\) denote the usual closed Euclidean unit ball in dimension \(d\).
For the central tile \eqref{eq:K},
\[
 K_n\cong\Ball^{n-1}\quad\Longleftrightarrow\quad n\in\{2,3,4\}.
\]
Moreover, for \(n\ge5\), some point of \(K_n\) has no local topological
chart of dimension \(n-1\), even with boundary.
\end{theorem}

\begin{theorem}[Boundary-sphere classification]\label{thm:frontier}
Let \(\partial_{S_n}K_n\) be the ambient boundary in \(S_n\), and give it
the subspace topology. Then
\[
 \partial_{S_n}K_n\cong S^{n-2}\quad\Longleftrightarrow\quad
 n\in\{2,3,4\}.
\]
For every \(n\ge5\), the marked point in the non-ball proof lies on the
ambient boundary and has no relative open neighborhood homeomorphic to an
open subset of \(\R^{n-2}\).
\end{theorem}

The Fibonacci and Tribonacci tiles give the interval and disk at the beginning
of this family. The Tribonacci construction goes back to Rauzy~\cite{rauzy}:
Ito and Kimura studied its boundary~\cite{ito}, and the closed-disk conclusion
is also a special case of Loridant's classification~\cite{loridant}.
For the Tetranacci tile Durand and Messaoudi constructed a boundary
automaton and asked about a two-sphere boundary~\cite{durand}. The
closed-three-ball question for this tile is recorded by Jolivet~\cite{jolivet}.
A statement about the sphere alone is not a substitute for a statement about
the filled tile; other three-dimensional self-affine tiles illustrate
the distinction~\cite{conner}. We use the closed-three-ball theorem for the
original Tetranacci tile~\cite{tetranacci}; \S\ref{sec:positive} records its
coordinate identification and the verification boundary.

The new distinction above order four is local. After finding two
source addresses of a point, one still has to exclude any further source
that might connect them. Our proof separates this question into two tasks.
First an integer carry bounds which cylinders can meet through a tile
interior. Then a separate address argument determines all cylinders
through the marked point. For \(5\le n\le9\) we verify a complete finite
residual graph. For \(n\ge10\) we prove a two-address theorem by reducing
an \emph{arbitrary} infinite address to one of finitely many periodic
templates at its own order and ruling out additional templates by
descent. Thus a table of many orders is not the reason the theorem holds
in all orders.

These are classifications of two specific properties for the classical
family. They do not classify the full homeomorphism types of the
non-ball tiles or their non-spherical boundaries. In particular,
Loridant's examples already show why the number of letters alone
cannot decide ballness for a varying substitution.

\section{The address model and the positive orders}\label{sec:positive}

Let \(e=e_0\), \(H=PM|_{S_n}\), \(\rho=\beta^{-1}\), and \(d=Pe\).
The characteristic polynomial is
\[
 f_n(t)=t^n-\sum_{i=0}^{n-1}t^i,\qquad
   (t-1)f_n(t)=1-(2-t)t^n .
\]
It follows that all roots other than \(\beta\) have modulus less than one:
for \(r>1\) sufficiently close to one, \(r^n(2-r)>1\), and Rouch\'e's
theorem gives \(n\) roots of \((t-1)f_n(t)\) inside \(|t|=r\).
The only possible point on the unit circle satisfying \(|2-t|=1\)
is \(t=1\), which is not a root of \(f_n\). Thus \(H\) contracts
exponentially and \(|\det H|=\rho\). We also have \(\rho+\cdots+\rho^n=1\).

A binary word or stream is called \emph{legal} if it avoids \(1^n\).
For a finite word \(W\) and a stream \(a\), in both cases ordered from
low powers to high, use
\[
\begin{gathered}
 C(W)=\sum_{i<|W|}W_iM^i e,\qquad
 \pi(a)=\sum_{i\ge0}a_iH^i d,\\
 K[W]=\{\pi(a):a\text{ is legal and begins with }W\}.
\end{gathered}
\]
Uniform convergence makes every cylinder \(K[W]\) compact.

\begin{lemma}[Literal address identification]\label{lem:literal}
The set \(K_n\) is the set of \(\pi(a)\) over all legal streams, and
every nonempty cylinder in this model is a subset of the original tile.
\end{lemma}
\begin{proof}
For each \(m\), the count vectors of proper prefixes of \(\sigma_n^m(0)\)
are exactly the \(C(W)\) with \(W\) legal of length \(m\).
Indeed, recursively decomposing \(\sigma_n^m(0)\) gives successive blocks
\(\sigma_n^{m-1}(0),\ldots,\sigma_n^{m-\min(m,n)}(0)\). If \(m<n\),
there is also the final letter \(m\). A prefix entering block \(k+1\)
has already traversed the first \(k\) blocks, contributing the top \(k\)
digits equal to one, then has a zero in position \(m-k-1\) and a legal
shorter word for the prefix inside the block. The final letter, when
present, accounts for the word with all \(m\) digits one. This proves
the assertion by induction. Since the iterates exhaust the fixed word,
their proper prefixes exhaust the prefixes in \eqref{eq:K}.
Padded legal words are dense in the compact space of legal streams, and
\(P C(W)=\pi(W0^\infty)\). Taking closures gives the claim.
\end{proof}

At \(n=2\), the single multiplier on \(S_2\) is \(-\rho\), with
\(\rho^2+\rho=1\). In units of \(d\), splitting a legal stream by its
first return word \(0\) or \(10\) gives the contractions
\(x\mapsto-\rho x\), \(x\mapsto1+\rho^2x\).
Their images of \([-1,\beta]\) are \([-1,\rho]\) and \([\rho,\beta]\).
Uniqueness of the compact fixed set shows that \(K_2\) is a nondegenerate
closed interval.

At \(n=3\), put \(a=b=1\) in Loridant's theorem for
\(1\mapsto 1^a2,\ 2\mapsto1^b3,\ 3\mapsto1\)~\cite{loridant}.
Its hypothesis \(2b-a\le3\) holds. Relabeling the three letters and
changing only the complementary projection space identifies that tile
with \eqref{eq:K}. Thus \(K_3\) is a closed disk.

At \(n=4\), the substitution in~\cite{tetranacci} is
\(1\mapsto12,\ 2\mapsto13,\ 3\mapsto14,\ 4\mapsto1\), exactly our
substitution after shifting all letter indices by one. Its theorem proves
the closed ball for the original central tile, not merely for a boundary,
a finite model, or an auxiliary cell. The frozen classification's
coordinate bridge explicitly transports the substitution, projection and
all infinite addresses between the two implementations; its endpoint is
\texttt{LiuClassification.standard\_four\_ball}. The separate four-letter
proof is a positive identification, not an inference from failure to find
a negative cut. This verifies \(K_4\cong\Ball^3\).

\section{A complete source cut forces local separation}\label{sec:geometry}

The geometry below uses a short-step graph on actual columns, not a
graph inferred from a bounded picture. Write \(z_W=M^{-|W|}C(W)\)
for the integer corner of \(W\). Put
\[
 T_\delta c=M^{-1}(c+\delta e)
  =(c_1,\ldots,c_{n-1},2c_0-\textstyle\sum_i c_i+\delta),\qquad
 \nu(c)=\min\{\textstyle\sum_i(c_i)^+,\sum_i(-c_i)^+\}.
\]
Thus \(z_{Wa}=T_a z_W\), and a difference of corners evolves by \(T_{a-b}\).

\begin{lemma}[Two monotone carry statistics]\label{lem:mon}
For integral \(c\) and \(\delta\in\{-1,0,1\}\),
\[
 \nu(T_\delta c)\ge\nu(c),\qquad
 \mathcal E(T_\delta c)-\mathcal E(c)
 =2(c_0-s)(c_0-s+\delta)\ge0,\quad
 \mathcal E(c)=\sum_i c_i^2-s^2,\quad s=\sum_i c_i.
\]
\end{lemma}
\begin{proof}
The new sum is \(c_0+\delta\); expansion proves the energy identity, and
two integers differing by at most one cannot have strictly opposite signs.
For \(g(t)=t^+\), use \(\nu(c)=\sum_i g(c_i)-g(s)\).
The change is \(g(2c_0-s+\delta)+g(s)-g(c_0)-g(c_0+\delta)\).
The two pairs have the same sum, and their absolute spacings are
\(|2(c_0-s)+\delta|\ge|\delta|\). Convexity gives the result.
\end{proof}

\begin{lemma}[Actual interior incidence]\label{lem:inc}
Every nonempty \(K[W]\) is regular closed in \(S_n\). For every
\(y\in\intt K_n\) and \(h\ge1\), the graph on the words \(W\) of
length \(h\) with \(y\in K[W]\), with edges
\(\nu(z_W-z_{W'})\le1\), is connected.
\end{lemma}
\begin{proof}
Let \(\lambda\) be the positive left eigenvector normalized by
\(\lambda e=1\), so \(\lambda_i=\sum_{j=1}^{n-i}\rho^j\).
For the integer strip \(\Gamma=\{z\in\Z^n:0\le\lambda z<1\}\), define
\[
 g(z)=Mz-\lfloor\beta\lambda z\rfloor e.
\]
The children of \(z\) are precisely the \(T_a z\) that lie in \(\Gamma\)
with \(a\in\{0,1\}\), since
\(\lambda T_a z=\rho(\lambda z+a)\). In particular a zero is always
allowed. Let \(T_z=Pz+\{\pi(a):a\text{ follows strip children from }z\}\).
These sets are compact and lie in \(Pz+K_n\): a block of \(n\) ones
would force the height to be at least one. Conversely the height along
any finite legal word from zero stays below one. In its reversed
\(\rho\)-expansion, each block of \(n\) digits is bounded by \(1^{n-1}0\),
and the entire repeated comparison word has value one.
Consequently \(T_0=K_n\). Bounded \(Pz\) and bounded \(\lambda z\)
give bounded \(z\), so the \(T_z\) are locally finite.

Every \(z\) reaches zero under \(g\). Its forward orbit has bounded
projection under the contracting recursion for \(Pg\), bounded height,
and hence a periodic tail. Along an inverse cycle,
Lemma~\ref{lem:mon} makes \(\mathcal E\) constant, so
\(c_0=s\) or \(c_0=s-a\) at each child step.
The sum \(c_0+a\) cannot decrease, and on the cycle it must stay \(s\).
The steps therefore rotate the coordinates, each of which is \(s\) or
\(s-1\). If \(s\le0\), all are nonpositive and the nonnegative height
forces zero. Otherwise all are nonnegative and the first coordinate
must be zero because \(\lambda_0=1\) and \(\lambda z<1\).
Rotation forces all coordinates zero in this case as well.
Thus \(H^kT_z\) is an actual central cylinder for all sufficiently large
\(k\), by prepending the child path from zero, using its zero self-loop
if necessary.

For coverage, lift \(H^{-m}y\) to the hyperplane \(\lambda s=0\),
round its last \(n-1\) coordinates down to \(k_i\), and use the
strip point
\[
 b(k)=\left(-\left\lfloor\sum_{i=1}^{n-1}\lambda_i k_i\right\rfloor,
 k_1,\ldots,k_{n-1}\right).
\]
Its distance to the lift is uniformly bounded, so \(H^m P b(k)\to y\).
Reading the \(m\) child steps from \(g^m b(k)\) and then zeros shows
that \(H^mP b(k)\in T_{g^m b(k)}\). The locally finite union of
the \(T_z\) is closed and therefore covers \(S_n\).
Baire's theorem now gives nonempty interior of a \(T_z\), and hence
of \(K_n\). After any legal prefix, appending a zero permits an
arbitrary legal tail. Thus each cylinder contains copies of \(K_n\)
with interiors arbitrarily close to each of its points, proving
regular closedness.

By splitting at the first zero, \(K_n\) is covered by \(n\)
affine copies with linear parts \(H,H^2,\ldots,H^n\).
Their volume ratios sum to \(\rho+\cdots+\rho^n=1\), so different
copies have measure-zero overlap. Iterate this division \(h\) times.
The resulting pieces have the same total volume and each determines
at least \(h\) digits. Grouping by those digits shows that distinct
depth-\(h\) cylinders have measure-zero overlap. Regular closedness
then says that neither may meet the other's interior. By using
a common depth \(k\) for two strip tiles, the same property holds
for distinct \(T_z\). In particular if \(y\in\intt K_n\), all
incident environment tiles \(H^hT_z\) have \(g^h z=0\) and
are original central cylinders.

Finally, suppose two level-\(h\) environment tiles contain \(y\).
Choose an address of \(y\) in each and follow them \(m\) levels to
corners \(w,w'\). The centers \(H^{h+m}Pw,H^{h+m}Pw'\)
tend to \(y\). In the last \(n-1\) coordinates, rounding along the
line segment between the corners, resolving simultaneous crossings
one coordinate at a time, gives a grid path. Applying \(b(k)\)
keeps the path within bounded distance of that segment and gives
strip steps with \(\nu\le1\). Its projected images at the fine scale
are uniformly close to \(y\). Every such projected center lies in
its own fine tile and thus in its ancestor at level \(h\).
The level-\(h\) tiles meeting sufficiently close to \(y\) actually
contain \(y\), by local finiteness and closedness. Applying \(g^m\)
to the fine grid path yields an incident level-\(h\) walk:
its steps still have \(\nu\le1\) by Lemma~\ref{lem:mon}, read
backwards. For \(y\in\intt K_n\) each ancestor is central, as already
shown. This connects the given cylinders.
\end{proof}

\begin{proposition}[A first-digit cut]\label{prop:cut}
Suppose the complete set of depth-\(h\) cylinders through a marked
\(x\in K_n\) contains both first digits, and every pair with different
first digits satisfies \(\nu(z_W-z_{W'})>1\). Then \(x\) has no
local \((n-1)\)-manifold chart with or without boundary.
\end{proposition}
\begin{proof}
Let \(F_i\) be the union of the incident depth-\(h\) cylinders with first
digit \(i\). Choose an open \(N\) about \(x\) disjoint from all
nonincident cylinders, a finite family. Then
\(K_n\cap N\subset F_0\cup F_1\).
By Lemma~\ref{lem:inc}, \(x\) is in the closure of the interior of
both \(F_i\), while
\[
 (\intt K_n)\cap N\cap F_0\cap F_1=\varnothing .
\]
Indeed an interior point in the intersection would require an edge
across the cut in its connected interior incidence graph.

If some subset \(C\subset K_n\) containing a relative neighborhood of
\(x\) were a closed ball, consider a small relative ball cap at the
preimage of \(x\), with image in \(N\) and in that neighborhood.
The cap's intersection with the open ball is connected, nonempty
and dense in the cap. Invariance of domain~\cite{brouwer} sends this part onto
a relatively situated ambient open subset of \(\intt K_n\).
It meets both \(F_i\) because their interiors accumulate at \(x\)
and the image is dense in a relative cap neighborhood. The last
display separates it by two disjoint nonempty closed subsets,
a contradiction. A local chart (including a half-space chart)
would supply exactly such a closed-ball subset, by taking a
small closed ball or closed half-ball in its coordinate domain.
\end{proof}

\section{The first-digit cut at orders five through nine}\label{sec:low}

Suppose \(X\in\Q^n\) is a rational lift of a marked point \(x=PX\).
For a stream \(w\) write
\[
 R_j=M^{-j}(X-C(w_{<j})).
\]
A legal \(w\) reaches \(x\) if and only if \((R_j)\) is bounded.
In one direction, its projected residual is the address of the
remaining legal tail, and
\(\lambda R_j=\rho^j\lambda X-\sum_{i<j}\rho^{j-i}w_i\)
is bounded. Together these bound the full residual. The converse
follows by multiplying its stable projection by \(H^j\) and taking
\(j\to\infty\).

For these five orders, take \(X=C(u)+M^{|u|}(I-M^{|v|})^{-1}C(v)\)
and the positive denominator \(D\) in the table. The resulting marked
point is \(\pi(uv^\infty)\), with lifts checked by multiplying out
\(I-M^{|v|}\) in the companion coordinates.
\begin{center}\small
\begin{tabular}{@{}ccll@{}}
\toprule
\(n\)&\(D\)& head \(u\)& period \(v\)\\
\midrule
5&2&\texttt{000011101110001100110}&\texttt{00110}\\
6&5&\texttt{00111011100010}&\texttt{001110}\\
7&3&\texttt{0000111111000110}&\texttt{1011100}\\
8&7&\texttt{0010110010110110101101110001110}&\texttt{00011110}\\
9&16&\texttt{110000011001100000100111110}&\texttt{01011010}\\
\bottomrule
\end{tabular}
\end{center}
The complete prefixes at their certified cut depths are:
\begin{center}\small
\begin{tabular}{@{}ccll@{}}
\toprule
\(n\)&depth \(h\)&first digit zero&first digit one\\
\midrule
5&10&\texttt{0000111011}&\texttt{1100100001}\\
6&6 &\texttt{001110}&\texttt{111000}\\
7&7 &\texttt{0000111}, \texttt{0010111}&\texttt{1110001}\\
8&6 &\texttt{001011}&\texttt{101001}\\
9&8 &\texttt{00011111}&\texttt{11000001}, \texttt{11011001}\\
\bottomrule
\end{tabular}
\end{center}
Applying the companion carry to every pair with different first
digits gives \(\nu=2\). In particular the three actual columns in
the seven-letter and nine-letter rows must not be shortened to a
selected pair. Counts in this table are columns at the stated depth,
not counts of all infinite addresses of every singular point.

Here is how the finite certificate establishes completeness rather
than empirical plausibility. The integer windows \(v_j=DR_j\)
evolve by \(v_{j+1}=T_{-Dw_j}v_j\). If their first coordinates are
\(s_j\), a forward shift \(S\) gives
\begin{equation}\label{eq:lowfilter}
 (1-S-\cdots-S^n)s_j=Dw_j .
\end{equation}
A graph state includes this window and its current run of consecutive
ones. The candidate graph is not assumed to include every allowed
edge. For each omitted but run-legal edge, a certified integer linear
form proves that its successor window cannot lie on a bounded
continuation, as follows.

Extend \(s_j\) by zero at negative indices and put
\(f(S)=1-S-\cdots-S^n\). Then
\(\|fs\|_\infty\le H_0=\max(D,n\|v_0\|_\infty)\).
The data provide an integer \(q(S)\), a positive integer \(\alpha\)
and a shift \(m\). If
\[
 E=\alpha S^m-qf,\qquad \alpha-\|E\|_1>0,\qquad
 H_0\|q\|_1\le(\alpha-\|E\|_1)B,
\]
the identity \(\alpha S^m s=qfs+Es\), on two-sided sequences,
bounds every already bounded solution by \(\|s\|_\infty\le B\).
This uses only integer coefficient sums.

For a row form \(\gamma=(a,g_1,\ldots,g_{n-1})\), use
\eqref{eq:lowfilter} to remove the first coefficient and advance
one time step:
\[
 \gamma\cdot v_j=aD w_j+(g_1+a,\ldots,g_{n-1}+a,a)\cdot v_{j+1}.
\]
After \(k\) steps let \(N_-,N_+\) sum the negative and the positive
removed coefficients, respectively, and let \(E_r\) be the terminal
row norm. Then every bounded continuation must satisfy
\begin{equation}\label{eq:band}
 DN_- -BE_r\le\gamma\cdot v_j\le DN_+ +BE_r .
\end{equation}
The appropriate form and \(k\) are given for each omitted run-legal
edge, with strict failure of one inequality on the candidate
\emph{successor}. Thus all legal bounded continuations from \(v_0\)
remain in the graph. Conversely an infinite path in this graph
obeys the exact recurrence and is bounded and legal, so reaches \(x\).
To determine precisely the prefixes with infinite extensions,
positive-ranked states have only edges to strictly smaller positive
ranks, while every rank-zero state has a rank-zero successor.
The rank-zero prefixes at the stated depth are therefore exactly
the second table. The full exact data and replay are included with
the manuscript, with checks summarized in Appendix~\ref{app:checks}.

\section{The complete high-order address fibre}\label{sec:high}

For \(n\ge10\) put \(p=n-1\), \(r=2p\), \(L=2n+4\).
For \(I\subset\{0,\ldots,p-1\}\) let \([I]\) be its length-\(p\)
indicator word. Define
\begin{equation}\label{eq:canonical}
\begin{aligned}
 U&=0001111\,0^{\,n-7}\,10010111\,0^{\,n-8}\,1110,\\
 Z&=111100000\,1^{\,n-7}\,01001010\,1^{\,n-10}\,0001,\\
 V&=\{5,p-3,p-2\},\qquad J=\{0,1,p-1\},\\
 A&=[V\cup\{4\}][V],\qquad B=[J\cup\{4\}][J].
\end{aligned}
\end{equation}
Both heads have length \(L\). For a cyclic word \(D\) of length \(r\),
write \(s_{D,t}\) for the rational lift of the period repeated starting
at phase \(t\). In particular
\[
 s_{D,0}=(I-M^r)^{-1}C(D),\qquad
 s_{D,t+1}=M^{-1}(s_{D,t}-D_t e).
\]
Set \(X=C(U)+M^L s_{A,0}\) and \(x_n=PX\).
All subscript arithmetic on a periodic word is taken modulo its length.

\begin{theorem}[Exactly two addresses]\label{thm:fiber}
For each \(n\ge10\), the legal address fibre of \(x_n\) consists exactly
of \(UA^\infty\) and \(ZB^\infty\).
\end{theorem}

\subsection{Quantifying over an arbitrary infinite address}\label{sec:compare}

Let \(w\) be any legal address reaching \(x_n\).
Its bounded residuals \(R_j\) were defined above. At time \(L+t\),
subtract the reference lift and put \(c_t=R_{L+t}-s_{A,t}\).
This is an integer trajectory: at \(t=0\) it is
\(M^{-L}(C(U)-C(w_{<L}))\), and its subsequent update is
\(T_{\delta_t}\) with \(\delta_t=A_t-w_{L+t}\). It is bounded.
For a comparison period \(D\) with integral displacement
\(q_t=s_{D,t}-s_{A,t}\), the sequence \(c_t-q_t\) is another bounded
integer trajectory, with digits \(D_t-w_{L+t}\).
Lemma~\ref{lem:mon} makes the energy of each such trajectory eventually
constant. We can use finitely many comparisons simultaneously:
the starting time may depend on \(w\). A uniform time will be
derived later, not presumed here.

We use two types of comparison periods:
\[
\begin{aligned}
 D_0(I)&=[I\cup\{4\}][I],          &&|I|=3,\quad4\notin I,\\
 D_1(I)&=[I\cup\{5\}][I\cup\{3,4\}], &&|I|=2,\quad I\cap\{3,4,5\}=\varnothing .
\end{aligned}
\]
If \(I(t)\) and \(V(t)\) are indicators, put
\(\Delta=I(t)-V(t)+\varepsilon(t^3-t^4+t^5)\) for type \(\varepsilon\).
In particular \(\Delta(1)=0\). Write \(g_j=-\Delta_j\) periodically
modulo \(p\) and set
\[
 u_0=p^{-1}\sum_{j=0}^{p-1}jg_j,\qquad u_{t+1}=u_t+g_t .
\]
The period sum of \(u_t\) is zero. Then
\(v_t=(u_t,\ldots,u_{t+p})\) updates by \(T_{g_t}\).
For type zero \(q_t=v_t\). For type one,
\(q_t=v_t+y_t\), where, within one full period,
\[
 y_4=e_p,\quad
 y_t=e_{p+4-t}-e_{p+5-t}\quad(5\le t\le p+4),\quad
 y_{p+5}=-e_0,
\]
and \(y_t=0\) at the other phases. Substitution in \(T_\delta\)
gives the required input \(A_t-D_t\). A periodic solution of this
affine recursion is unique, because \(I-M^r\) is invertible.
This proves the formulas and the integrality criterion
\begin{equation}\label{eq:moment}
 q_t\in\Z^n\ \text{for every }t
 \quad\Longleftrightarrow\quad\sum_{i\in I}i\equiv-4\varepsilon\pmod p.
\end{equation}
In fact \(\sum jg_j=2p-\sum_{i\in I}i-4\varepsilon\),
and \(v_t+y_t\) is integral exactly when \(u_0\) is integral.

Let \(x_t=(c_t)_0\), \(S_t=\sum_i(c_t)_i\), and write
\(h_t=x_t-S_t\), \(k_t=h_t+A_t-w_{L+t}\).
The difference of the two trajectories for \(w\) and a comparison
satisfies \((h_t-h'_t)(k_t-k'_t)=0\) at late times, where primes
refer to the analogous statistics of \(q_t\) with input \(A_t-D_t\).
The reference \(A\) gives \((h',k')=(0,0)\).
For an ordinary residue \(j\ne4\pmod p\) we can find a type-zero
integral comparison with \((h',k')=(0,2A_t-1)\) at that residue.
If \(j\in V\) take \(I=J\). Otherwise choose a triple
\(\{j,k,-j-k\}\) modulo \(p\) with no repeated element and excluding
\(4\). This requires avoiding \(k=j,4,-2j,-j-4\) and the at most
two solutions of \(2k=-j\), possible because \(p\ge9\).
Thus \(h_t=0\) at every ordinary late phase. At residue \(4\),
the type-one comparison \(I=\{p-3,p-1\}\) gives
\((h',k')=(-1,0)\) and \((1,0)\) in the two halves of the period.
Together with \((0,0)\), this forces \(k_t=0\) at that residue.
The assertions about the comparison pairs follow at once by reading
the first coordinate and sum of \(v_t+y_t\).

The update of the sum and the new last coordinate now gives
\[
 \begin{array}{ll}
 t\ne4\pmod p:&x_t=S_t,\quad x_{t+n}=S_{t+1},\\
 t=4\pmod p:&S_{t+1}=S_t,\quad x_{t+n}=x_t .
 \end{array}
\]
Combining two ordinary rows gives \(S_{t+p}=S_t\) away from the
residues \(4,5\). If \(b_m=S_{4+mp}=S_{5+mp}\), the ordinary
row at \(3+(m-1)p\), the exceptional row at \(4+mp\), and the
ordinary row at \(5+(m+1)p\) give \(b_{m-1}=b_{m+1}\).
In particular \(S_t,x_t\) and the digits are eventually \(2p\)-periodic.

Extend the period backwards as a virtual periodic word \(D\) with
phases measured from \(L\). Write \(e'=b_0-b_1\) with \(b_0,b_1\)
the eventual values on the even and odd half periods. At residue \(4\)
the digit equation gives \(e'=A_4-D_4\in\{0,1\}\).
The differences of the first and second halves of \(D\) at
residues \(3,4,5\) are \(-e',1-2e',e'\), and zero at the other
residues; this follows by using
\(A_t-D_t=S_{t+1}-x_t\) in the displayed updates.
Summing the same relation over the first half gives
\(\sum_{j<p}D_j=4-e'\): \(S_p=S_0\), and the only exception
to \(x_t=S_t\) contributes \(e'\). If \(e'=0\), the common part
of the halves therefore has size three and avoids \(4\).
If \(e'=1\), the common part has size two and avoids \(3,4,5\).
These are precisely \(D_0(I)\) and \(D_1(I)\).

Far enough into the periodic tail, \(R_{L+t}\) and \(s_{D,t}\)
have the same stable projection. They are rational, and \(P\) is
injective on \(\Q^n\). Indeed a nonzero Perron eigenvector has a
ratio of consecutive coordinates equal to \(\beta\), which is
irrational by the rational-root test. Hence the two residuals agree
as rational vectors and \(q_t=c_t\) at the late phases.
This proves that the virtual period of \emph{any} reaching address
has the type and integral displacement in~\eqref{eq:moment}.

\subsection{A uniform cutoff from the last differing digit}

Write \(\widehat D\) for the virtual stream prolonged to all positions,
with phase zero at \(L\). The eventual equality of digits with \(w\)
does not yet give a common bound on how late it starts.
For a real prefix define \(a_j=\sum_{i<j}w_i\rho^{\,j-i}<1\)
and for the virtual period define
\(a_j^\circ=\sum_{i\ge1}\widehat D_{j-i}\rho^i\).
Every cyclic five-window of either period type contains a zero.
For type zero this follows because there are only four distinct
positions modulo \(p\) carrying ones. In type one, a five-window of
ones would use all five positions \(I\cup\{3,4,5\}\);
the digits at \(3,4\) and \(5\) are in opposite halves, and
a five-window crossing a half-period seam cannot use all three.
Therefore
\[
 1-a_j^\circ\ge1-\sum_{i=1}^5\rho^i>\rho^6 \qquad(n\ge10).
\]
Also \(0<\rho^L\lambda X<\rho^3\). To see this, subtract the
backward periodic expansion of \(A\) from the reversed prefix \(U\),
padded by zeros. The first strict difference is \(0111\) versus
\(0110\) when \(n\ge11\), and \(0111001\) versus \(0111000\)
when \(n=10\). Each remaining admissible tail has discounted
value at most one; these particular tails have value strictly
less than one, since they are finite or have a zero in every
five-window. The first difference gives positivity, and the
common first three digits give the strict upper bound.

If \(j\) is the last place where \(w_j\ne\widehat D_j\), the
future projections at \(j+1\) agree, so again the rational
residuals at that position agree. The relation
\(\lambda R_{j+1}=\rho(\lambda R_j-w_j)\), and its periodic
counterpart, give
\[
 \rho^j\lambda X=(w_j-\widehat D_j)+a_j-a_j^\circ .
\]
The strict positivity of the left side, \(a_j<1\), and
\(a_j^\circ\ge0\) rule out \(w_j-\widehat D_j=-1\).
It must be \(1\), so \(\rho^j\lambda X\ge1-a_j^\circ>\rho^6\).
If \(j\ge L+3\), the earlier upper bound gives the opposite strict
inequality. Thus every actual address has a prefix of length
\[
 T=L+3=2n+7
\]
followed by the virtual period starting at phase \(3\).

\subsection{Exact prefix equation and the seven base cases}

For a given template \(D\) let \(q=(I-M^{2p})^{-1}(C(D)-C(A))\)
and \(\operatorname{rot}_3D\) denote its phase-three rotation.
For a legal concatenation \(W(\operatorname{rot}_3D)^\infty\)
with \(|W|=T\), equality of projected points is equivalent to
equality of rational lifts:
\begin{equation}\label{eq:prefix}
 C(W)=C(U)+M^L\bigl(C(D_{<3})-q\bigr).
\end{equation}
This follows by stepping the periodic lift forward three times;
the rational lifts are unique by the injectivity of \(P\) on \(\Q^n\).

For a fixed \(D\) there is at most one candidate \(W\).
In fact, \(N_j=\one^{\mathsf T}M^j e\) counts the legal words of
length \(j\), by the prefix induction in Lemma~\ref{lem:literal}.
Sort legal length-\(T\) words lexicographically from the highest
digit down, indexing from zero. The rank of \(W\) is
\(\sum_{j<T}W_jN_j=\one^{\mathsf T}C(W)\), since a 1-digit may
be replaced by a zero followed by any legal lower word.
Thus the sum of coordinates of the right hand side of
\eqref{eq:prefix} determines the candidate, if it exists. Greedy
unranking recovers its digits; every coordinate and the join
to the periodic tail must still be checked.

For \(10\le n\le16\), an exact check lists the subsets in both
template types, solves for \(q\), and checks \eqref{eq:prefix} and
the legal concatenation. The supplementary replay uses fraction
arithmetic for the periodic linear system, rather than assuming
the asserted integral cases. The outcome is:
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\(n\)&10&11&12&13&14&15&16\\
\midrule
templates&71&105&148&201&265&341&430\\
integral displacements&8&11&14&18&21&25&29\\
actual reaching pairs \((W,D)\)&2&2&2&2&2&2&2\\
\bottomrule
\end{tabular}
\end{center}
Every retained pair is one of \((UA_{<3},A),(ZB_{<3},B)\).
This checks \(1561\) templates, including \(126\) integral
displacements. It is not a search to some arbitrary address length:
the previous argument has already bounded the last mismatch for
every reaching stream.

\subsection{Deletion of a fixed column in all higher orders}\label{sec:descent}

Represent a word by its polynomial, starting with the coefficient at
degree zero. The map \(t^j\mapsto M^j e\), \(0\le j<n\), is a
unimodular change of integer basis: the vectors are triangular
with diagonal entries one. Work in the quotient by \(f_n\), where
\(t^n(2-t)=1\). Define \(s=2-t\) and rewrite the prefix difference
in three rows:
\[
 F=W-U-t^L D_{<3}=F_0+t^nF_1+t^{2n}F_2,\qquad \deg F_2\le6 .
\]
With \(\Delta\) as above, put
\begin{equation}\label{eq:row}
 G=sF_0+F_1,\qquad K=t^5\Delta-(t-1)^2G,\qquad
 E=sK-(t-1)^2F_2 .
\end{equation}
Here \(K\) is a polynomial, not the tile \(K_n\).
The pair \((W,D)\) satisfies \eqref{eq:prefix} if and only if
\(f_n\mid E\). Indeed, in the quotient,
\((1-t^{2p})q=D-A=(1+t^p)\Delta\): the equality in the second
template type follows because the discrepancy is
\(t^3(t^n(2-t)-1)\). The factors \(1\pm t^p\) are invertible
in the rational quotient, since \(I-M^{2p}\) is invertible.
It follows that \((1-t^p)q=\Delta\), so
\eqref{eq:prefix} becomes \((1-t^p)F+t^L\Delta=0\).
Multiplying by the unit \(ts^3\) gives \(E=0\), using
\(ts-1=-(t-1)^2\). This is a two-way criterion even before an
integrality check on \(q\), and divisibility is integral because
\(f_n\) is monic.

In particular the second canonical pair really does reach at
every order. Its rows and period difference are
\[
 \begin{aligned}
 F_0&=1+t+t^2-t^4-t^5-t^6+\sum_{j=9}^{n-1}t^j,\\
 F_1&=t-t^5-t^7+t^8+\sum_{j=10}^{n-1}t^j,
 &F_2&=t^3-1-t-t^2,\\
 \Delta&=1+t-t^5+t^{n-2}-t^{n-4}-t^{n-3}.
 \end{aligned}
\]
Substitution into \eqref{eq:row}, with
\((1-t)\sum_{j=k}^{n-1}t^j=t^k-t^n\), gives
\(E=(3-8t+5t^2+t^3-t^4)f_n\), including empty sums at \(n=10\).
Both \(UA^\infty\) and \(ZB^\infty\) are legal: the long blocks
in their heads are interrupted by zeros, their joins have fewer than
\(n\) consecutive ones, and their periods have a zero in every
five-window. The first pair reaches by the definition of \(x_n\).

Now let \(n\ge17\) and consider \emph{any} reaching pair.
If \(E=Q f_n\), the degree bound in \eqref{eq:row} gives
\(\deg Q\le4\) and evaluation at one gives \(Q(1)=0\).
Therefore \(E_i=0\) for \(4\le i<n\). The short row
\((t-1)^2F_2\) has degree at most eight, so
\(2K_i=K_{i-1}\) for \(9\le i<n\).
In the two length-\(n\) rows of \(W\) denote the digits by \(a_i,b_i\).
For \(9\le i\le16\), the nonzero parts of the reference rows
have already ended, and
\[
 G_i=C_i=2a_i-a_{i-1}+b_i\in[-1,3].
\]
Now
\(K_{11}=\Delta_6-C_{11}+2C_{10}-C_9\) has absolute value at most nine,
whereas the recurrence gives \(K_{11}=16K_{15}\).
Thus \(K_{11}=0\), and the recurrence gives zero throughout the
needed interior columns, in particular \(K_{13}=K_{14}=0\).
For \(11\le i\le16\) this gives
\begin{equation}\label{eq:convex}
 C_i-2C_{i-1}+C_{i-2}=\one_{\{i-5\in I\}}.
\end{equation}
The fixed exceptional positions of \(\Delta\) do not contribute here:
\(6\le i-5\le11<n-4\).

The sequence \(C_9,\ldots,C_{16}\) has nondecreasing integer
slopes. The pairs
\[
 (0,-1),\quad (2,3),\quad (-1,-1),\quad (3,3)
\]
are forbidden at consecutive positions by \(C_i=2a_i-a_{i-1}+b_i\).
A strict fall from \(C_{12}\) to \(C_{13}\) would require four
strict descents in the range \([-1,3]\), and a strict rise would
require four strict ascents; the resulting lists \(3,2,1,0,-1\)
and \(-1,0,1,2,3\) both contain forbidden pairs.
Thus \(C_{12}=C_{13}\ge0\). A further strict rise to \(C_{14}\)
could only give \(0,1,2,3\) at the right endpoint, again impossible.
We obtain \(C_{12}=C_{13}=C_{14}\in\{0,1,2\}\).
If this value is zero, the three \(a\)'s are zero; if it is
two they are one; if it is one, each \(a_i=a_{i-1}\).
Hence \(a_{13}=a_{14}\), \(b_{13}=b_{14}\), and
\eqref{eq:convex} at \(i=14\) gives \(9\notin I\).
Both digit columns of the period at position nine in their
respective halves are therefore zero.

Delete column \(14\) from each long row of \(W\) and column \(9\)
from each half of \(D\), obtaining \(W',D'\) at order \(n-1\).
Let \(\partial_j\) mean deletion of coefficient \(j\).
If the coefficients of \(P\) in positions \(j-k,\ldots,j\)
are constant, deletion \(\partial_j\) commutes past multiplication
of \(P\) by any polynomial of degree at most \(k\); it suffices to
check a monomial shifted across that constant window. Also
\(\partial_{j+k}(t^kP)=t^k\partial_j P\).
For the rows in \eqref{eq:row}, deletion commutes with
\(s\) on \(F_0\), with \((t-1)^2\) on \(G\), and with \(s\)
on \(K\), by the copy and constant-column identities just proved.
The term \(t^5\Delta\) deletes at \(14\) exactly when
\(\Delta\) deletes at \(9\). Reference positions in \eqref{eq:canonical}
shift consistently, and the short row is unchanged. Finally
the coefficients \(10,\ldots,14\) of \(f_n\) are constant,
so deletion commutes with \(Q\) and \(\partial_{14} f_n=f_{n-1}\).
In sum, the new row expression is
\[
 E'=\partial_{14}E=Q f_{n-1}.
\]
By the two-way criterion it reaches the desired lower-order point.

The deletion must also preserve the legal infinite join. The
deleted digit of either long row copies its predecessor, so no
two 1-runs are joined by deleting a zero. A new forbidden
\(n-1\) run would be an old run avoiding both deletions.
Before the first deletion there are only \(14<n-1\) digits.
Between them there are \(n-1\) digits, which cannot all be one
since the next deleted digit copies the last such digit and
would have made \(n\) ones in the original word. After the second
deletion, at most \(n-8\) remaining head digits can join at most
four ones at the start of the new phase-three tail. Each half of
that tail is a period of the stipulated form after deletion of a
zero at position nine; the first five digits of the rotated
period are not changed. Its period has only seven ones and length
\(2(n-2)>n-1\). This excludes the remaining new forbidden runs.

The map \((W,D)\mapsto(W',D')\) is injective on reaching pairs:
recover each removed head digit by copying its predecessor
and put back zero in each removed period position. The two
canonical pairs shorten to their respective canonical pairs
at order \(n-1\), since the head deletions occur in constant
filler and the high markers shift by one. Thus any additional
reaching pair above order \(16\) would produce an additional
pair one order down. The finite base, induction, and the two
verified canonical pairs complete the proof of Theorem~\ref{thm:fiber}.

\section{A constant-depth cut and the classification}\label{sec:conclusion}

For \(n\ge10\) Theorem~\ref{thm:fiber} identifies precisely the
cylinders through \(x_n\) at every depth. The first eight digits in
the two addresses are \(00011110\) and \(11110000\).
Their successive differences are \(-1,-1,-1,0,1,1,1,0\).
The first eight updates start with zero in the queue; the appended
coordinates in order are the successive differences of these
digit differences (with the previous difference initially zero).
Thus the relative carry is
\[
 (0^{\,n-8},-1,0,0,1,1,0,0,-1),\qquad \nu=2.
\]
This is the requisite cut. Its depth is independent of \(n\), in
contrast to the cutoff \(2n+7\) used for \emph{proving completeness}.
At orders \(5\) through \(9\) the cuts of \S\ref{sec:low} have depth
at most ten. By Lemma~\ref{lem:mon}, the first-digit split persists
under all refinements, giving a single common depth ten at every
\(n\ge5\). Proposition~\ref{prop:cut} gives a genuine non-manifold
point of the original \(K_n\). Together with \S\ref{sec:positive}
this proves Theorem~\ref{thm:main}.

There are two distinct uniformities in this argument. The integer
descent handles \emph{all} potential addresses across orders,
even when their initially observed prefixes are long. The short
geometric cut tests only the interaction of the \emph{certified}
incident cylinders. No amount of shortening the cut would by
itself discharge address completeness. This is why the explicit
Pentanacci and Hexanacci cases~\cite{pentanacci,hexanacci}, which
can be checked on their own, do not replace the high-order proof.

\section{The ambient boundary}\label{sec:boundary}

We use a local criterion, stated separately because a non-ball theorem
alone does not settle the boundary question.

\begin{lemma}[Three persistent complementary parts]\label{lem:three-persistent}
Let \(F\subset\R^{d+1}\) be compact, with \(d\ge2\), and let \(x\in F\).
Suppose that \(N\setminus F\), for an open neighborhood \(N\) of \(x\),
is the disjoint union of three relatively clopen subsets, each having
\(x\) in its closure. Then \(F\) has no open \(d\)-manifold chart at \(x\).
\end{lemma}
\begin{proof}
Use coefficients in \(\mathbb F_2\). If \(V\subset U\subset N\) are
nested Euclidean open balls centered at \(x\), the inclusion induces a
map \(\widetilde H_0(V\setminus F)\to\widetilde H_0(U\setminus F)\) of
rank at least two. Choose one point from each part in \(V\), and take
the two differences of point classes relative to the third. The
continuous map labeling the three parts in \(U\setminus F\) sends
these classes to independent classes in the reduced \(H_0\) of a
discrete three-point space.

For the upper bound, suppose that \(F\) has a \(d\)-manifold chart at
\(x\). Choose \(U\) sufficiently small that \(F\setminus U\ne\varnothing\).
In the one-point compactification \(S^{d+1}\) of the ambient space, let
\(C_U=S^{d+1}\setminus U\) and \(X_U=F\cup C_U\); define analogous
compact sets for \(V\). Natural Alexander duality for arbitrary compact
subsets, in its Čech cohomology form~\cite[Theorem 3.44 and the subsequent
remark]{hatcher}, gives
\[
 \widetilde H_0(U\setminus F)
 \cong\check H^d(X_U)
 \cong\check H^d(X_U,C_U)
 \cong\widetilde{\check H}{}^d\bigl(F/(F\setminus U)\bigr).
\]
The second isomorphism uses \(d\ge2\) and the contractibility of the
closed ball \(C_U\). The last uses the quotient property of Čech
cohomology on compact pairs and the identification
\(X_U/C_U\cong F/(F\setminus U)\). The analogous isomorphisms for \(V\)
are compatible with \(X_U\subset X_V\) and \(C_U\subset C_V\).
Thus complement inclusion corresponds to pullback by the collapse map
\[
 F/(F\setminus U)\longrightarrow F/(F\setminus V).
\]
Take a relatively open \(d\)-ball \(W\) about \(x\) inside \(F\cap U\).
Shrink \(V\) so \(F\cap V\subset W\). The collapse map then factors
through \(F/(F\setminus W)\), the one-point compactification of \(W\),
homeomorphic to \(S^d\). In degree \(d\) the intervening reduced
cohomology has dimension one, contradicting the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frontier}]
Suppose first \(n=2,3,4\), and let
\(h:\Ball^{n-1}\to K_n\subset S_n\) be the homeomorphism of
Theorem~\ref{thm:main}. The image under \(h\) of the open ball is
ambiently open by invariance of domain, because the domain and \(S_n\)
have the same dimension. Conversely, apply invariance of domain to
\(h^{-1}\) restricted to the ambient interior of \(K_n\). Its image is
an open subset of \(\R^{n-1}\) contained in the closed unit ball, and
so lies in the open ball. Hence \(h\) identifies the two interiors
exactly. The complements in the two compact sets are their ambient
boundaries, giving \(\partial_{S_n}K_n\cong S^{n-2}\).

For \(n\ge5\), use the same marked point \(x\) and the fixed \(N,F_0,F_1\)
of Proposition~\ref{prop:cut}. The point \(x\) belongs to both \(F_i\).
The proof of that proposition shows
\((\intt K_n)\cap N\cap F_0\cap F_1=\varnothing\), so \(x\) is on the
ambient boundary. In \(N\setminus\partial_{S_n}K_n\) the three sets
\[
  N\cap\intt K_n\cap F_0,\qquad
  N\cap\intt K_n\cap F_1,\qquad N\setminus K_n
\]
are a relatively clopen partition. Indeed the two closed cylinder
unions partition the interior part, and the interior part and
exterior part are complementary relatively open subsets of the
complement of the frontier. The two interiors accumulate at \(x\)
by the proposition; the exterior does so because \(x\) is a boundary
point. Apply Lemma~\ref{lem:three-persistent} with \(F=\partial_{S_n}K_n\)
and \(d=n-2\). The uniform cut for \(n\ge10\) uses the proven completeness
of the address fibre, not a finite-dimensional extrapolation. This
proves both the local assertion and the failure of the sphere
homeomorphism for every \(n\ge5\).
\end{proof}

\appendix
\section{Finite replay and proof-assistant correspondence}\label{app:checks}

The low-order replay checks the exact marked lift, the residual
filter, the elimination bands, every permitted transition,
every omitted run-legal transition, and the rank conditions.
Its outcome is given below. In the high-order base it checks
all coordinates of the periodic and prefix equations and the
full join, with no floating-point decisions.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(n\)& graph states&retained edges&excluded run-legal edges&rank-zero states&cut\\
\midrule
5&40&41&38&37&10\\
6&36&37&35&35&6\\
7&82&86&77&74&7\\
8&145&146&144&66&6\\
9&589&594&581&112&8\\
\bottomrule
\end{tabular}
\end{center}
The deterministic Python replay reads the supplied fixed integer
data, and can also reconstruct those data from the frozen Lean
declarations. The title theorem is not verified by Python alone:
the infinite-address reduction, descending implication, and local
topology are mathematical proofs.

The historical combined Lean \(4.33.1\) source has the endpoint
\begin{center}
\texttt{LiuClassification.liu\_n\_bonacci\_closed\_ball\_iff}.
\end{center}
Its hypothesis is \(2\le n\); it states that a homeomorphism
between \texttt{standardFixedTile n} and the ordinary closed
Euclidean \((n-1)\)-ball exists if and only if \(n\le4\).
The equivalent three-value statement is exported separately.
The \href{https://github.com/smilexiaoyu/LiuLiuMath-Research/blob/0110ca5d99b4a55197ba8a1ba9f89798265b3b20/works/classical-n-bonacci-rauzy-ball-classification/verification/README.md}{fixed whole-tile archive and verification guide}
gives the exact sources and replay scope.
For orientation through the source:
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.56\linewidth}@{}}
\toprule
Mathematical step & Lean module or declaration (relative name)\\
\midrule
Original prefix closure and address model & \texttt{ModelFixedWord};
 \texttt{standardFixedTile\_eq\_fullTile}\\
Positive orders & \texttt{LiuClassification.Two}, \texttt{ThreeBall},
 \texttt{FourBall}; point-preserving identification modules\\
Five finite residual graphs & \texttt{SourcesLow5} through \texttt{SourcesLow9};
 \texttt{LowSourcesCase5} through \texttt{LowSourcesCase9}\\
Arbitrary address, template and cutoff & \texttt{SourcesAddressOrbit},
 \texttt{SourcesMarkBounds}\\
Seven base cases and actual deletion & \texttt{SourcesBase10} through \texttt{SourcesBase16};
 \texttt{ModelSourceDeletion}, \texttt{SourcesCanonicalDeletion}\\
Two-address theorem & \texttt{Sources.high\_fiber\_iff}\\
Uniform depth-ten geometry and endpoint & \texttt{LiuClassification.NonballCore};
 \texttt{original\_local\_separation}, \texttt{no\_closedBall\_neighborhood}\\
\bottomrule
\end{tabular}
\end{center}
The archived combined source audit lists only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound} for the endpoint.
Its rules for separate source rebuilds and proof-item replays are
documented in the accompanying verification report; those checks
have different scopes. The separate five- and six-order notes are useful independent checks
of those cases, not substitutes for the all-order argument.

The formal boundary classification is in Lean~4.36.0, on the same
literal fixed-word tile. Its endpoint
\texttt{BonacciBoundary.fixedTile\_frontier\_sphere\_iff\_orders}
has hypothesis \(2\le n\). It states that the ambient frontier of
\texttt{standardFixedTile n} is homeomorphic to the unit sphere in
\texttt{EuclideanSpace \(\mathbb R\) (Fin (n-1))} exactly when
\(n=2\), \(n=3\), or \(n=4\). The checked positive branch computes the two interval endpoints
for order two, identifies the order-three frontier via six arcs
forming a Jordan curve, and glues two closed boundary pieces at
order four along their common circle to the two hemispheres of
a sphere. These are direct boundary proofs after identifying the
original tile in the ambient coordinates, not a formal replay of
the two applications of invariance of domain used in the written
positive proof. In the negative range the code uses the actual
marked cut and an integral singular-homology argument with
Mayer--Vietoris, rather than the Čech--Alexander proof in
\S\ref{sec:boundary}. The archived audit gives only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}
for each classification. The whole-tile and boundary endpoints
are supplied in separate locked versions; this is not a claim
of a single combined build. The source-only archive for the boundary
classification has SHA-256
\begin{center}
\texttt{a43b4fd45874cd645badcde4d345e011fa79125cdb6e56b0f2ced366d1bd8c15}.
\end{center}

\subsection*{AI-assisted work}
OpenAI's ChatGPT assisted with research, manuscript preparation and
formalization. The scope of the Lean developments is specified above.

\subsection*{Licence}
The manuscript and its LaTeX source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The verification files have separate licensing; see the source package.

\end{document}